\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.91]{helvet}

\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.32in,textheight=8.73in,heightrounded,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{booktabs,array,tabularx,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15364B}
\definecolor{teal}{HTML}{00615E}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,
 pdftitle={Strongly Polynomial Weighted Bipartite Matching in O(m sqrt(n)) Operations},
 pdfauthor={Kazuki Matoya},pdfsubject={Algorithms and data structures},
 pdfkeywords={weighted bipartite matching, assignment problem, strongly polynomial algorithms, Lean 4}]{hyperref}
\usepackage{bookmark}
\setlist{nosep,leftmargin=1.65em,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathsf T}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\nn}[1]{\lVert #1\rVert_w}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\ot}{\widetilde{O}}
\newcommand{\bnd}{\mathcal B}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\thinspace #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\thinspace #1}}
\newcommand{\titletext}{Strongly Polynomial Weighted Bipartite Matching\\[3pt]in \(O(m\sqrt n)\) Operations}
\title{\vspace{-3.0em}\Large\bfseries\color{ink}\titletext\par\vspace{-10pt}}
\author{\large Kazuki Matoya}
\date{\vspace{-8pt}\small
  \href{https://github.com/tomabou/bi_matching_strong}{%
    Lean 4 proof\enspace\textperiodcentered\enspace
    \texttt{github.com/tomabou/bi\_matching\_strong}}}
\begin{document}
\maketitle
\vspace{-3.0em}
\begin{abstract}
We give a deterministic algorithm for weighted bipartite matching with arbitrary real edge weights. On an edge list with \(n\) vertices and \(m\) records it finds a minimum-cost perfect matching or detects infeasibility, and also finds a maximum-weight matching of unrestricted size, in \(O(1+m\sqrt n)\) unit-cost arithmetic and comparison operations. The bound is independent of weight magnitudes and gaps. The weighted step reduces a feasible simple instance to a subgraph in which every perfect matching is optimal. A clipped logarithmic potential protects all optimal matchings as the algorithm alternates between a price direction and a cost residual. A hierarchy of dynamic graph reductions maintains both choices and reports the edges whose coefficients need attention. We formalize the algorithm in Lean 4. One theorem relates the answers, termination, operation count and a polynomial bound on intermediate encoding lengths for rational inputs to the evaluation of a single program. The constants are large, and the result is asymptotic.

\end{abstract}
\section{Introduction}\label{sec:intro}

For an unweighted bipartite graph, a perfect matching is a certificate of feasibility. With costs on the edges, how much more work does it take to ensure optimality? A natural strategy is to find prices that make an optimal matching tight and then solve an unweighted problem on the tight edges. The difficulty lies in finding enough exact information about these prices. Two perfect matchings can differ in cost by an arbitrarily small amount, even when every individual cost lies between zero and one.

We show that the weighted problem admits the classical \(m\sqrt n\) operation bound of bipartite cardinality matching \cite{HK} in a model with exact arithmetic. The algorithm never needs to know how small a nonzero cost difference can be. It asks a different question at each step. Can one change the prices profitably, or is the part of the cost vector unexplained by prices large enough to make progress itself? Either answer pays for a fixed increase in a potential. Once the residual vanishes, all remaining perfect matchings have the same cost.

\begin{theorem}[Main result]\label{thm:main}
There exist a single deterministic program and a constant \(C>0\) with the following property. Given the two side sizes and a list of \(m\) numbered edges on \(n\) vertices with arbitrary real weights, the program terminates and returns both
\begin{enumerate}[label=\textup{(\roman*)}]
\item a minimum-cost perfect matching, or a failure symbol exactly if none exists, and
\item a maximum-weight matching among all matchings, including the empty one.
\end{enumerate}
The two lists of original edge records and the operation count \(T\) are independent of the initial scratch memory. In the model of Section~\ref{sec:model},
\[
 T\le C(1+m\lfloor\sqrt n\rfloor).
\]
The arithmetic trace has length at most \(3T\). For rational inputs of binary length \(B_{\rm in}\), starting with blank scratch memory, every recorded number has a representation with numerator and positive denominator of polynomial bit length in \(B_{\rm in}\).
\end{theorem}

The quantifier order matters. A single finite program works at every size, including with negative costs, ties, parallel edges, isolated vertices and unequal side sizes. For example, on a \(2\times2\) graph with cost matrix
\(\left(\begin{smallmatrix}5&3\\1/2&-1/2\end{smallmatrix}\right)\),
the cheapest perfect matching has cost \(7/2\), while the heaviest unrestricted matching is a single edge of weight \(5\). The two objectives use the same input numbers. The polynomial length guarantee concerns exact representations of arithmetic values. We count field operations, including multiplication and division, at unit cost and make no bit-time claim.

\subsection{Comparison with earlier work}

Kuhn's Hungarian method \cite{Kuhn} gives the primal--dual perspective on assignment. In a shortest augmenting path implementation, a single search with Fibonacci heaps takes \(O(m+n\log n)\) time \cite{FT}. Up to \(n\) searches give \(O(nm+n^2\log n)\), independent of the magnitudes of the costs. Hopcroft and Karp \cite{HK} instead group short augmentations in phases for the cardinality problem. Gabow and Tarjan \cite{GT} obtained a closely related bound for weighted assignment by scaling integer costs. The number of scales introduces a dependence on the largest absolute cost.

\begin{table}[ht]
\centering\small
\caption{Selected exact bounds on nonempty graphs without isolates, so \(n=O(m)\). Here \(n\) counts both sides, \(W\ge2\) bounds absolute integer costs, and a tilde suppresses powers of \(\log n\).}\label{tab:related}
\setlength{\tabcolsep}{6.5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xlll@{}}
\toprule
Method & Bound & Data & Randomized\\
\midrule
Hopcroft--Karp (cardinality)~\cite{HK} & \(O(m\sqrt n)\) & Unweighted & No\\
Fredman--Tarjan (Fibonacci heaps)~\cite{FT} & \(O(nm+n^2\log n)\) & Real & No\\
Gabow--Tarjan (cost scaling)~\cite{GT} & \(O(m\sqrt n\log(nW))\) & Integer & No\\
van den Brand et al.\ (matching)~\cite{vdb} & \(\ot((m+n^{3/2})\log^2 W)\) & Integer & Yes\\
Chen et al.\ (min-cost flow)~\cite{Chen} & \(m^{1+o(1)}\) & \(W=n^{O(1)}\) & Yes\\
van den Brand et al.\ (min-cost flow)~\cite{Det} & \(m^{1+o(1)}\) & \(W=n^{O(1)}\) & No\\
\midrule
This work (Theorem~\ref{thm:main}) & \(O(m\sqrt n)\) & Real & No\\
\bottomrule
\end{tabularx}
\end{table}

For integral data the comparison changes substantially. Van den Brand et al.\ \cite{vdb} handle perfect bipartite \(b\)-matching and maximum-weight matching. In the flow formulation of perfect matching, each left vertex sends one unit, each right vertex receives one unit, and each edge has unit capacity. Integral feasible flows are precisely perfect matchings. Chen et al.\ \cite{Chen} and van den Brand et al.\ \cite{Det} give randomized and deterministic almost-linear bounds for minimum-cost flow with polynomially bounded integral data. A recent preprint by Wice \cite{Wice} reports expected \(O((m+n)\log^{O(1)}(n+W))\) time for integral data. These results can give smaller running times when the numerical hypotheses hold. Clearing denominators can make \(\log W\) depend on the input bit length, and arbitrary real costs may have no common scaling to integers.

For \(m=\Theta(n)\), the heap-based assignment bound specializes to \(O(n^2\log n)\) and ours to \(O(n^{3/2})\). For \(m=\Theta(n^2)\), the bounds are \(O(n^3)\) and \(O(n^{5/2})\), respectively. The gap to integer cost scaling is the factor \(\log(nW)\) in its operation bound. These comparisons concern asymptotic upper bounds. In particular, the size test in the verified program selects a simpler augmenting path algorithm on every feasible internal graph with at most \(2^{7600}\) edges. The faster branch is of theoretical interest.

\paragraph{Connection with weighted linear matroid intersection.}
Our treatment of arbitrary real weights draws on the author's strongly polynomial algorithm for weighted linear matroid intersection \cite[Sections~5.5 and~5.7]{Matoya}. Both algorithms fit weights by price differences. How small can the absolute residuals be if we allow \(k\) exceptions? For \(s\) pairs, the quantile lemma \cite[Lemma~5.4]{Matoya} finds a fit with few errors above a threshold \(\lambda\). If \(\lambda>0\), every admissible fit has more than \(k\) errors above \(\lambda/(4s+2)\). Our Lemma~\ref{lem:all} constructs one price that approximately minimizes the sum of capped absolute residuals for every cap at once. Section~\ref{sec:quantile} shows how choosing the cap \emph{after} fitting recovers both counts, with a different allowance for exceptions.

In matroid intersection the largest residuals define a smaller recursive problem, and refinements of equal-price classes bound the work. In matching the threshold sets the scale for finding a price that remains useful after edge deletions. Subtracting \(p_u-p_v\) from \(c_{uv}\) shifts every perfect matching's cost by the same amount. Section~\ref{sec:progress} shows how to use the residuals themselves to update edge scales and measure progress by a clipped logarithmic potential.

The bounds can be compared directly on a graph with \(q\) vertices per side and \(m>0\) edges. Give edge \(uv\) the unit columns \(e_u\) and \(e_v\) in two \(q\times m\) matrices. Common independent sets are exactly matchings, and those of size \(q\) are perfect. Negating the costs converts minimization to maximization. The general Las Vegas algorithm \cite[Theorem~1.1]{Matoya} uses \(O(mq^{3/2}\log^{O(1)}(2q))\) expected operations. Our deterministic algorithm works directly with the endpoints and uses \(O(m\sqrt q)\) operations.

\paragraph{Methods and formal verification.}
Our use of a dynamic cut query and a tree representation of price differences draws on the dual approach to decremental flow of van den Brand et al.\ \cite[Sections 4--5]{Dual}. We use ideas from deterministic cut--matching games \cite[Theorem 2.5]{CutGame} and sparse-cut maintenance of expander decompositions \cite[Sections 3--4]{Hua}. Here we also need a price with small weighted absolute residual, a way to protect that guarantee through deletions, and a way to apply the resulting dense vector updates with a bounded number of individual reports.

In formal verification, Abdulaziz, Ammer and Madlener \cite{PD} study primal--dual arguments including the Hungarian method in Isabelle/HOL. Abdulaziz and Ammer \cite{Capacity} analyze capacity scaling for minimum-cost flows, and IsaGraphLib \cite{Isa} develops verified efficient graph algorithms. Our Lean theorem joins the optimization guarantee to a bound on the actual evaluation of a typed program. The proof of polynomial intermediate lengths checks that same program, including the branch tests, indices and division operations.

\subsection{Where the time goes}

On a feasible simple graph with \(s\) edges, we spend \(O((s+1)^{5/4})\) operations on the weighted reduction. Simplicity gives \(s\le n^2\), so \(s^{5/4}\le s\sqrt n\). This leaves room for two unweighted searches. The following three facts explain why the reduction fits.
\begin{enumerate}
\item \emph{Progress without precision.} A potential for each optimum bounds the length of any sequence of legal updates. It also rules out a deletion of any edge used by that optimum (Section~\ref{sec:progress}).
\item \emph{Two queries on the same smaller graph.} A tree and a set of exceptional edges compress the price problem and its dual direction problem together. A separate reporting structure turns an implicit vector addition into a short list of coefficient changes (Sections~\ref{sec:oracle}--\ref{sec:updates}).
\item \emph{A fixed recursion and a uniform bound.} Sixteen levels suffice. A strict exponent inequality absorbs all logarithmic factors before the unweighted searches are added (Section~\ref{sec:time}).
\end{enumerate}
Sections~\ref{sec:model} and~\ref{sec:formal} describe the program and its numerical certificate. We give the mathematical arguments and the interfaces between the data structures here. For the individual data-structure invariants and instruction counts we identify the corresponding proofs in the accompanying Lean development.

\section{The costed program and the two reductions}\label{sec:model}

\subsection{A single evaluation for the result and its cost}

An instance consists of two natural numbers \(n_L,n_R\) and a list of records \((i,u,v,c)\). The record numbers \(i\) are distinct natural numbers, \(0\le u<n_L\), \(0\le v<n_R\), and \(c\in\R\). Numbering need not be consecutive. We put \(n=n_L+n_R\) and write \(m\) for the list length. A matching is a list drawn from the input in which neither left nor right endpoints repeat. Perfectness requires coverage of both sides. The input promises are mathematical hypotheses on records. The program receives the data alone.

A program is a finite expression built from a fixed collection of primitives, pairing, composition, case analysis, list scans, bounded iteration with early exit and single-cell memory access. Counts and indices are natural numbers. Scalar arithmetic, order tests, Boolean operations, the constants zero and one, and fixed-arity reference operations cost one each. Division performs a zero test and a second operation, returning zero for a zero divisor. Integer subtraction truncates at zero, and integer quotient rounds down for a positive divisor. A list or binary cell contains references. Opening it reveals just the top constructor and its fields. Scratch arrays have a single current state, with no primitive for global initialization, copying, equality or traversal.

Write \(P(x,S)\Downarrow(y,S',t)\) for evaluation with input \(x\), store \(S\) and charge \(t\). In particular, the following are the costs of some \emph{whole} expressions, including their control operations.
\begin{center}\small
\begin{tabularx}{.97\linewidth}{@{}lX@{}}
\toprule
Expression & Evaluation and charge\\
\midrule
Pure pair & Evaluate both components and add their charges plus one.\\
Stateful sequence & Evaluate the second on the first result and updated store. Add both charges and three.\\
Branch & Evaluate the test and just the selected arm. Add their charges and one.\\
Pure scan body loop & Pay one at the empty list and \(6+t_i\) for cell \(i\) with body cost \(t_i\).\\
Pure bounded loop & Pay \(6+t_i\) for each executed iteration and two on reaching zero fuel.\\
Read or write & One indexed access with reference handling, totaling two or five, respectively.\\
\bottomrule
\end{tabularx}
\end{center}
Setup expressions, including the iteration bound, are evaluated separately. A stateful scan pays three additional operations per body evaluation and two for combining the results. Large constants are synthesized from small ones. For example, a fixed power \(x^k\) takes \(4k+1\) operations in the corresponding expression, and the integer square root routine on \(d\) takes at most \(38d+11\).

For a concrete scan, take a list of \(a\) weights and an initial value \(z\) as an input pair. A branch on a supplied pair of weights returns their minimum using one comparison, one projection and one control step. The scan body first projects the pair consisting of the accumulator and the new weight from its environment. This projection and the sequential composition bring the body cost to five. The list and \(z\) each cost one projection. The scan constructor and the final empty test cost one each. The minimum of the list together with \(z\) therefore costs \(4+11a\), even when \(a=0\).

In Lean the indices of \code{Code} and \code{Cmd} record mathematical denotations. Evaluation pattern matches on the program constructors. An induction proves equality of the value projection with the index. This distinction is important for graphs. A proof can identify the effects of a sequence of cell updates with multiplication by an incidence matrix. The program must still perform the cell updates. The language supplies neither a primitive for applying an arbitrary function nor a constructor that assigns a time to a supplied answer. All the bounds below concern this evaluator.

\subsection{From arbitrary inputs to feasible simple graphs}

Write
\[
 R(n,m)=1+m\big\lfloor\sqrt{\min(n,2m)}\big\rfloor .
\]
We retain the minimum in this expression until the last step, since a pair of large vertex counts can be supplied together with very few records. The outer program has the following structure. Each line abbreviates a costed subprogram.

\begin{center}
\begin{minipage}{.96\linewidth}
\small\hrule\medskip
\textbf{Algorithm 1}\quad Two matching objectives\\[2pt]
\textsc{PerfectSolve}\((G)\)
\begin{enumerate}[label=\arabic*.,leftmargin=2.1em]
\item Keep a cheapest representative for every endpoint pair, forming \(G_0\).
\item Run the unweighted perfect matching search on \(G_0\). Return \(\mathsf{none}\) on failure.
\item Compute the size parameter \(L\) of \(G_0\). If the size tests pass, run Algorithm~2. Otherwise compute the tight graph by exact augmentations.
\item Run the unweighted search again on the returned subgraph and return its answer.
\end{enumerate}
\smallskip
\textsc{Both}\((G)\)
\begin{enumerate}[label=\arabic*.,leftmargin=2.1em]
\item Set \(A\gets\textsc{PerfectSolve}(G)\). Index the original records by number.
\item Compact the incident vertices and build the mirror graph \(H\) with negated costs.
\item Set \(P\gets\textsc{PerfectSolve}(H)\). Return \(A\) and the original-side part of \(P\), restoring the original records.
\end{enumerate}
\medskip\hrule
\end{minipage}
\end{center}

\paragraph{Parallel edges and scratch memory.}
The map \((u,v)\mapsto un_R+v\) is injective on admissible pairs. An initial scan writes the cells that can be read during representative selection. Further scans compare costs and retain a consistent representative on ties. Replacing any selected parallel record by the representative preserves feasibility and cannot increase the cost. Each scan takes \(O(1+m)\) operations, irrespective of the address range. The algorithm uses the same principle for numbering the endpoints that occur. It never scans an array of \(n_Ln_R\) cells. The scratch independence proof relates two executions by equality on the initialized, observable cells. It propagates this relation through both invocations, including all their control tests.

\paragraph{The mirror graph.}
Discard isolates for the unrestricted objective. Put a copy of each remaining vertex on the opposite side. Add each original edge and its copy with cost \(-c_e\), and join each vertex to its copy at zero cost. Any matching of weight \(w\) gives a perfect matching of cost \(-2w\) by reflection and completion with zero links. Conversely, the original and reflected parts of any perfect matching project to two matchings with weights at most the unrestricted optimum \(w^*\). Its cost is at least \(-2w^*\), and equality forces both projected weights to equal \(w^*\). The graph is always feasible, including when empty. It has at most \(2n\) vertices and \(4m\) edges, since at most \(2m\) vertices are incident. The construction and projection use a constant number of linear scans.

\paragraph{The unweighted search.}
The feasibility test rejects unequal sides or a side larger than the edge count before allocating work by vertex. For equal sides of size \(q\le m\), the implementation uses a height-limited alternating search with \(H=1+\lfloor\sqrt q\rfloor\). A left vertex \(u\) has a label \(\ell(u)\). A right vertex \(v\) has rank \(\rho(v)\) equal to its mate's label, or zero when free. The search maintains \(\ell(u)\le \rho(v)+1\) on every edge. At the end of the first search all remaining free left vertices have label \(H\). Summing the inequalities over a hypothetical perfect matching cancels exactly the labels of the matched vertices, leaving
\[
 H\cdot\#\{\text{free left vertices}\}\le q.
\]
Failure of this test proves infeasibility. Otherwise at most \(H\) more augmentations are needed. The final searches reset the labels and use height one for each reachability search. A failed exhaustive search certifies that no augmentation exists.

In the first search, a cursor advances through each row at most once per label before a relabel can restart the row. The initial allowance for cursor moves and relabels is \(H(m+q)+m\). Traversals down the alternating stack and retreats are paired, with at most \(q\) further completions. The second stage uses the height-one allowance at most \(H+1\) times. Accounting also for setup and collection gives the explicit bound \(60000R(n,m)\) in \code{HK.P.solve\_spec}. This is the short-path deficit argument behind the square root in our implementation.

\subsection{The specification of the weighted step}\label{sec:reduced}

Let \(E_0\) be the simplified edge list after a successful first search, with \(m_0\) edges and \(n_0=2q\) vertices. A \emph{reduction} is a sublist \(E\) of \(E_0\) containing every minimum-cost perfect matching of \(E_0\), such that every perfect matching on \(E\) is minimum-cost in \(E_0\). The quantifier over optima starts after parallel-edge selection. Feasibility and this specification imply success of the second search.

Orient each edge from left to right. Define the incidence operator by \((Bp)_{uv}=p_u-p_v\), and let \(b\) equal \(1\) on the left and \(-1\) on the right. If \(x\) is the incidence vector of a perfect matching, then
\begin{equation}\label{eq:invariance}
 B^\T x=b,\qquad (c-Bp)^\T x=c^\T x-b^\T p .
\end{equation}
The following exact dual certificate will also be used to analyze the dynamic algorithm.

\begin{lemma}[A common price]\label{lem:common}
There is a price \(p^*\) with \(r^*=c-Bp^*\ge0\) on \(E_0\) and \((r^*)^\T x^*=0\) for every optimal perfect matching \(x^*\). Its tight edges form a reduction.
\end{lemma}
\begin{proof}
Take an optimum and give each forward arc length \(c_e\). Add the reverse of each matched arc with length \(-c_e\). A negative closed walk would contain a negative simple cycle, since repeated vertices allow a walk to be split. A two-arc reversal of the same edge has length zero. Any other such cycle alternates, and reversing membership along it would strictly improve the optimum. Thus distances to a new sink reached from every vertex by a zero-length arc are finite. These distances serve as \(p^*\). The triangle inequalities give feasibility and equality on matched edges. By \eqref{eq:invariance}, every optimum has the same zero sum of nonnegative slacks. Conversely any all-tight perfect matching attains \(b^\T p^*\).
\end{proof}

For the small-size branch the program constructs a certificate by primal--dual augmentations. It grows an alternating tree of tight edges, moves prices by the least slack to a new right vertex, and augments when that vertex is free. A complete obstruction contradicts feasibility. Each successful price adjustment preserves dual feasibility and tightness of the matching while enlarging the search. At most \(q\) augmentations, each with at most \(q\) such extensions and linear scans, suffice. The verified cost to return the tight sublist is at most \(1200(m_0+1)^3\). The same dual proof supplies Lemma~\ref{lem:common} in Lean. The dynamic branch uses only existence of the certificate.

\section{Eliminating edges without a precision parameter}\label{sec:progress}

We now prove the part of the reduction that is independent of the data structure. Choose \(M=2^L\) with \(L\ge16\) and \(m_0+n_0\le M\), and fix \(1\le K\le M\). Here \(K\) measures the allowed loss in the two queries. For a current set of edges \(E\), let \(B\) denote its incidence operator and \(w_e>0\) an auxiliary coefficient. The input costs \(c_e\) remain fixed. Write
\[
 \nn{v}=\sum_{e\in E}w_e|v_e|,\qquad
 \TV_w(z)=\nn{Bz},\qquad g=b-B^\T w .
\]
As long as any perfect matching \(y\) remains, \(g=B^\T(y-w)\). In particular \(g^\T z=0\) whenever \(Bz=0\), also on disconnected graphs.

\subsection{The two queries and the update rule}

The \emph{price query} supplies \(p\) and a scalar \(\Gamma\). With \(h=c-Bp\) it satisfies
\begin{equation}\label{eq:price}
 \nn{h}\le\Gamma\le K\nn{c-Bx}\qquad\text{for every price }x .
\end{equation}
The \emph{direction query} supplies \(d\) and \(J_d>0\) satisfying
\begin{equation}\label{eq:cut}
 g^\T d\ge0,\qquad \TV_w(d)\le J_d,\qquad
 J_d|g^\T z|\le K(g^\T d)\TV_w(z)\qquad\text{for all }z .
\end{equation}
Thus the queries provide usable upper bounds even when the represented directions are implicit. If \(g=0\) one may take \(d=0,J_d=1\). Define
\[
 \delta=\frac{1}{16K^2},\qquad \varepsilon=\frac{\delta}{8},\qquad
 \eta=\frac{\delta}{64},\qquad A(t)=\max\{1/4,t\}.
\]
Each live edge carries a real scale \(s_e\), possibly negative. We maintain, at query times,
\begin{equation}\label{eq:coeff}
 u_e=\frac1{A(s_e)},\qquad |u_e-w_e|\le\varepsilon w_e,\qquad
 \tfrac12 M^{-4}\le w_e\le 5 .
\end{equation}

\begin{center}
\begin{minipage}{.96\linewidth}
\small\hrule\medskip
\textbf{Algorithm 2}\quad Dynamic reduction of a feasible simple graph\\[2pt]
Set \(E\gets E_0\) and \(s_e,w_e\gets1\) for all \(e\in E\). Initialize the query and reporting structures.\\
\textbf{Repeat} at most \(N_{\rm step}=1+2^{15}K^4 M(1+7L)\) times
\begin{enumerate}[label=\arabic*.,leftmargin=2.1em]
\item Obtain \(\Gamma,g^\T d,J_d\) and the representations of \(h,Bd\). If \(\Gamma=0\), return \(E\).
\item Choose the increment
\[
 \Delta=\begin{cases}
 -\eta Bd/J_d & \text{if }g^\T d\ge\delta J_d,\\
 \eta h/\Gamma & \text{otherwise}.
 \end{cases}
\]
\item Apply the increment implicitly, so \(s'\gets s+\Delta\). Collect the reported edges \(H\).
\item Delete the edges \(e\in H\) for which \(s'_e>M^4\). For each remaining \(e\in H\), set
\(w_e\gets M^{-30}\lfloor M^{30}/A(s'_e)\rfloor\). Leave other coefficients unchanged.
\item Retain \(s'\) on surviving edges and propagate changes before the next query.
\end{enumerate}
\medskip\hrule
\end{minipage}
\end{center}

The floor in step 4 is implemented by a bounded search. Section~\ref{sec:updates} shows that the reporting rule preserves \eqref{eq:coeff}. A scale above \(M^4\) need only be tested for deletion when its edge is reported. We first prove correctness assuming these local conditions.

\subsection{Progress in either direction}

Fix any optimum \(x^*\) of the initial simple graph. For the analysis, keep the scale of a deleted edge fixed at its value just before deletion. Define
\begin{equation}\label{eq:potential}
 f(t)=\log A(t)+\frac{t-A(t)}{A(t)},\qquad
 \Phi(s)=\sum_{e\in E_0}\big(f(s_e)-x^*_e s_e\big).
\end{equation}
Below \(1/4\) we use the tangent to the logarithm at \(1/4\). Thus a scale may cross zero without a singularity. The algorithm never evaluates a logarithm or reads \(x^*\).

\begin{lemma}[One update]\label{lem:progress}
If \(x^*\) survives at the start of a step with \(\Gamma>0\), then
\[
 \nn{\Delta}\le\eta,\qquad (u-x^*)^\T\Delta\ge\tfrac78\eta\delta,\qquad
 \Phi(s+\Delta)-\Phi(s)\ge\tfrac12\eta\delta .
\]
The first two expressions use the live coordinates.
\end{lemma}
\begin{proof}
The norm bound follows directly from \eqref{eq:price} or \eqref{eq:cut}. In the first branch, \(B^\T x^*=b\) gives
\[
 \frac{(u-x^*)^\T\Delta}{\eta}
 =\frac{g^\T d-(u-w)^\T Bd}{J_d}\ge\delta-\varepsilon .
\]
In the other branch put \(\lambda=K\delta\). By \eqref{eq:cut}, \(|g^\T z|\le\lambda\nn{Bz}\) for every \(z\). Apply this to \(z=p^*-p\), where \(p^*\) is the common price of Lemma~\ref{lem:common}. On the current edges let \(S=\nn{r^*}\). Since \(h=r^*+Bz\), we have \(\nn{Bz}\le S+\Gamma\) and \(\Gamma\le KS\). Nonnegativity and tightness of \(r^*\) now give
\begin{align*}
 (w-x^*)^\T h
 &= S-g^\T z\\
 &\ge (1-\lambda)S-\lambda\Gamma\\
 &\ge \big((1-\lambda)/K-\lambda\big)\Gamma .
\end{align*}
Replacing \(w\) by \(u\) loses at most \(\varepsilon\Gamma\). The resulting coefficient is at least \(1/(2K)\ge7\delta/8\). This proves the second assertion even when the optimal value is zero or negative.

For the last assertion, let \(\ell_a(t)=\log a+(t-a)/a\). For \(a\ge1/4\), the inequality \(\log y\le y-1\) gives \(\ell_a(t)\ge f(t)\), with equality at \(a=A(t)\). If \(|r|\le A(t)/2\), then \(A(t+r)\ge A(t)/2\) and \(|A(t+r)-A(t)|\le|r|\). Consequently
\[
 f(t+r)=\ell_{A(t+r)}(t)+\frac{r}{A(t+r)}
 \ge f(t)+\frac{r}{A(t)}-2\left(\frac{r}{A(t)}\right)^2 .
\]
Here \(\sum_e u_e|\Delta_e|\le(1+\varepsilon)\eta\le2\eta\), so the hypothesis holds coordinatewise. Summing the inequalities and bounding the sum of squares by the square of the sum yields an increase of at least \(7\eta\delta/8-8\eta^2\ge\eta\delta/2\). Deleting an edge leaves its contribution frozen.
\end{proof}

\begin{proposition}[Preservation and termination]\label{prop:protect}
For any sequence respecting \eqref{eq:price}--\eqref{eq:coeff}, all initial optimal perfect matchings survive, and the number of updates is strictly less than \(N_{\rm step}\). If each query and update finishes, Algorithm~2 returns a reduction.
\end{proposition}
\begin{proof}
Initially \(\Phi=-q\). Inductively suppose that \(x^*\) has survived \(j\) updates, all scales are at most \(5M^4\), and \(\Phi\ge-q+j\eta\delta/2\). Just before the next update, \eqref{eq:coeff} implies \(s_e\le3M^4\) for all live edges. Their changes have absolute value at most \(2M^4\eta\). Thus the upper bound on all scales persists. Lemma~\ref{lem:progress} supplies the next potential lower bound before any deletion.

For \(t\le5M^4\), we have \(f(t)\le7L\), and \(f(t)-t\le-1\) by the tangent at one. Every summand of \eqref{eq:potential} is at most \(7L\). If an edge of \(x^*\) had new scale at least \(M^2\), its summand would be at most \(7L-M^2\). This would force \(\Phi\le 7ML-M^2<-M\) since \(1+7L<M\). This contradicts \(\Phi\ge-q\). Thus no edge of \(x^*\) reaches the deletion threshold. The argument applies to every initial optimum on the same sequence of states.

Finally \(-q+j\eta\delta/2\le 7ML\) gives \(j\le2^{15}K^4 M(1+7L)\). Hence the loop cannot exhaust its fuel on updates. At return, \(\Gamma=0\) and all \(w_e>0\), so \(c=Bp\) on every live edge. By \eqref{eq:invariance} all surviving perfect matchings have cost \(b^\T p\), and at least one initial optimum survives.
\end{proof}

The proof uses no lower bound on a positive residual. Exact zero is forced by a finite upper bound on the number of successful nonzero steps. The remaining issue is the cost of making those steps.

\paragraph{Two updates on the example of Section~\ref{sec:intro}.}
Consider two states satisfying the local coefficient conditions. These illustrate the update rule in isolation. The size test sends this small input to the augmentation routine. Initially \(w_e=1\) and \(g=-b\). The price residual cannot vanish, since the two perfect matchings have different costs. Taking \(d=-b/2\) gives \(Bd=-{\bf1}\), \(g^\T d=2\) and \(J_d=4\). This ratio is exact, since \(g=-B^\T({\bf1}/2)\). The first branch increases all four scales by \(\eta/4\).

Now suppose all four scales equal two and all coefficients equal \(1/2\). Then \(g=0\). Take \(p_L=(4,1/2)\) and \(p_R=(0,1)\). Only edge \(00\) has a nonzero residual, equal to one. For every price, subtracting the sum of the two off-diagonal residuals from that of the two diagonal residuals gives one. Hence \(\Gamma=1/2\) is optimal. The second branch adds \(2\eta\) to the scale on \(00\) alone. Replacing the cost \(5\) by \(4+\alpha\) for any \(\alpha>0\) changes the residual to \(\alpha\) and the bound to \(\alpha/2\), leaving the increment unchanged.

\section{One smaller graph for both queries}\label{sec:oracle}

A direct implementation of Algorithm~2 would scan the live edges in every iteration. We describe the algebra that permits a smaller instance to stand in for most of these edges. The graphs in the recursion can be nonbipartite. We retain an orientation to define price differences and use undirected capacities for cuts. The gain functional at each level is represented in the form \(g=B^\T a\) for some edge vector \(a\). This hypothesis is needed at query times only.

\subsection{Two invariants for a period}\label{sec:period}

Fix a period of at most \(k\) edge edits. A change of coefficient is a deletion followed by an insertion. Let \(E_{\rm start}\) denote the edge set at the start of this period, with new versions treated as new records. For a set \(A\subseteq E_{\rm start}\), put
\[
 D_A(x)=\sum_{e\in E_{\rm start}\setminus A}w_e|c_e-(Bx)_e|.
\]
We need the following two properties, constructed in Section~\ref{sec:construction}.

\paragraph{A price protected against deletions.}
At the start, select a price \(p_0\) and an exceptional set \(F_0\subseteq E_{\rm start}\) of controlled size such that
\begin{equation}\label{eq:robust}
 R_0:=D_{F_0}(p_0)\le A_0 D_A(x)
 \qquad (|A|\le k,\ \text{all }x).
\end{equation}
This is a simultaneous guarantee. Minimizing the full residual once would allow a single subsequent deletion to destroy the guarantee. The surviving edges of \(E_{\rm start}\setminus F_0\) form the ordinary graph \(H\). All remaining live edges, including every insertion, are exceptional and form \(F\). Write \(R_E(x)=\nn{c-Bx}\). The deleted initial edges give an admissible \(A\), hence \(R_0\le A_0 R_E(x)\) throughout the period. In particular \(R_0\) can be kept unchanged when ordinary edges disappear.

\paragraph{A tree of refining partitions.}
Only deletions affect \(H\). The leaves of the tree represent vertices. Each node \(X\) below the root represents a set of leaves with parent \(\pi X\) and capacity \(a_X=w(\partial_H X)\). Nodes at equal height partition the leaves and can split as time advances. For any values \(z\) at leaves, there exists an extension \(q\) satisfying
\begin{equation}\label{eq:extension}
 \sum_X a_X|q_X-q_{\pi X}|\le\chi\,\TV_{H,w}(z).
\end{equation}
The extension is a comparison witness. Computing it during a query would be too expensive.

\subsection{Keeping old cuts}

Mark the endpoints of every exceptional edge seen during the period and retain each mark until the period ends. Let \(Z\) be the marked set. A node is active if it has a marked descendant. Also retain the root \(o\). For each active nonroot node \(X\), keep a saved set \(\widehat X\) and capacity \(t_X\) such that
\begin{equation}\label{eq:saved}
 X\subseteq\widehat X,\qquad X\cap Z=\widehat X\cap Z,\qquad
 w(\partial_H\widehat X)\le t_X\le2a_X .
\end{equation}
For an inactive node set \(\widehat X=\varnothing\) and \(t_X=0\). A refresh sets \(\widehat X=X\) and takes the current cut capacity. Between refreshes ordinary edges can only disappear, so the first capacity inequality persists. Refresh if \(2a_X<t_X\), if a split moves marks to a new name, or if a new mark would violate agreement. No nesting of the saved sets at different heights is needed.

Form the child graph on the active nodes and \(o\). For \(t_X>0\) add an edge \(X\to\pi X\) with capacity \(t_X\) and cost zero. Copy each exceptional edge between its leaves, retaining its capacity and replacing its cost by \(c_e-(Bp_0)_e\). The omission of a zero-capacity edge leaves the corresponding vertex and gain contribution intact. Use primes for child data. Define
\begin{equation}\label{eq:lift}
 \mathcal L q=q_o{\bf1}+\sum_X(q_X-q_{\pi X}){\bf1}_{\widehat X}.
\end{equation}
Inactive terms vanish. On marked leaves the sum telescopes to the leaf value. Define \(P\) by copying the child exceptional coordinate on each exceptional row, and using
\({\bf1}_{\widehat X}(u)-{\bf1}_{\widehat X}(v)\)
in tree column \(X\) on each ordinary row \(uv\). Directly from \eqref{eq:saved} and \eqref{eq:lift},
\begin{equation}\label{eq:columns}
 B\mathcal L=PB',\qquad
 \sum_e w_e|P_{ef}|\le w'_f\quad\text{for each child edge }f .
\end{equation}
For a tree column the sum is the cut of the saved set. For an exceptional column it is the capacity of that edge. This inequality holds before any cancellation of signs, a fact used again in Section~\ref{sec:updates}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,vertex/.style={draw=ink,fill=white,circle,inner sep=2pt,minimum size=6.6mm,font=\small},markedvertex/.style={vertex,fill=ink,text=white}]
\foreach \dx in {0,6.95} {
 \begin{scope}[xshift=\dx cm]
 \draw[teal!7,fill=teal!7,rounded corners=5pt] (-.62,-.57) rectangle (2.03,.55);
 \draw[teal,line width=.8pt,rounded corners=5pt] (-.62,-.57) rectangle (2.03,.55);
 \draw[ink,densely dashed,rounded corners=6pt] (-.82,-.8) rectangle (3.64,.77);
 \node[teal,font=\small] at (.66,-.34) {\(X\)};
 \node[ink,font=\small] at (3.25,-.51) {\(\widehat X\)};
 \node[markedvertex] (a) at (0,0) {\(a\)};
 \node[vertex] (b) at (1.48,0) {\(b\)};
 \node[vertex] (c) at (2.96,0) {\(c\)};
 \node[markedvertex] (d) at (4.44,0) {\(d\)};
 \draw[->,ink] (a) -- (b);
 \draw[->,ink] (b) -- (c);
 \draw[->,ink] (c) -- (d);
 \draw[->,ink] (a) to[bend left=44] node[above,font=\scriptsize]{exceptional \(+1\)} (d);
 \ifdim\dx pt=0pt
  \draw[->,teal,very thick] (c) -- node[above,font=\small]{\(+1\)} (d);
  \node at (2.02,-1.14) {\small Saved direction \({\bf1}_{\widehat X}\)};
 \else
  \draw[->,teal,very thick] (b) -- node[above,font=\small]{\(+1\)} (c);
  \node at (2.02,-1.14) {\small Corrected direction \({\bf1}_X\)};
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{All capacities are one. The marks are \(a,d\). After \(c\) leaves the current part \(X\), the saved cut still has capacity one. Adding \(-{\bf1}_{\{c\}}\) transfers the ordinary price difference from \(cd\) to \(bc\) while leaving the exceptional difference on \(ad\) unchanged.}\label{fig:saved}
\end{figure}

\subsection{Lifting the answers}

\begin{lemma}[One recursive level]\label{lem:lift}
Suppose the child meets \eqref{eq:price} and \eqref{eq:cut} with factor \(K'\ge0\) and gain \(g'=\mathcal L^\T g\). With the two invariants above, the parent can use the common factor
\begin{equation}\label{eq:loss}
 A_0+3\chi+K'\big(1+2\chi(1+A_0)\big).
\end{equation}
\end{lemma}
\begin{proof}
Since \(g=B^\T a\), identity \eqref{eq:columns} represents \(g'\) by \(P^\T a\) on child edges. Let \(r_0=c-Bp_0\) on \(H\) and zero on \(F\). For the child's price \(q\) and residual \(h'\), return
\[
 p=p_0+\mathcal L q,\qquad h=r_0+Ph',\qquad
 \Gamma=R_0+\Gamma'.
\]
Identity \eqref{eq:columns} gives \(h=c-Bp\) and \(\nn{h}\le\Gamma\). Conversely, extend \(x-p_0\) from the leaves by \eqref{eq:extension}, and restrict to active nodes. The exceptional residuals are unchanged. The tree contribution to the child objective is at most
\[
 2\chi\TV_{H,w}(x-p_0)\le 2\chi\big(R_E(x)+R_0\big).
\]
Applying the child guarantee to this competitor and using \eqref{eq:robust} proves the price bound.

For the direction, compare the lifted child answer \(\mathcal L d'\) with every local direction
\[
 v_X={\bf1}_{X}-{\bf1}_{\widehat X},\qquad J_X=a_X+t_X .
\]
Local directions vanish at the marks and cost at most \(J_X\) by the triangle inequality. The lifted answer has the same gain and can use its original denominator by \eqref{eq:columns}. Ignore zero denominators, whose gains vanish since \(g\) is represented. Choose the greatest absolute gain per unit denominator, orienting its sign to make the gain nonnegative. If all gains vanish take the zero answer with denominator one. Denote the selected ratio by \(\rho\).

For any \(z\), take an extension \(q\) in \eqref{eq:extension} and write \(q'\) for the restriction to active nodes and the root. Telescoping the \emph{current} indicators at the leaves gives the exact correction formula
\begin{equation}\label{eq:tel}
 z=\mathcal L q'+\sum_X(q_X-q_{\pi X})v_X .
\end{equation}
By \eqref{eq:saved}, \(\sum_X |q_X-q_{\pi X}|J_X\le 3\chi\TV_w(z)\), while \(\TV_{w'}(q')\le (1+2\chi)\TV_w(z)\). Applying \(g^\T\) to \eqref{eq:tel} and using the child direction guarantee bounds \(|g^\T z|\) by
\(\rho(3\chi+K'(1+2\chi))\TV_w(z)\).
Both estimates fit \eqref{eq:loss}.
\end{proof}

\paragraph{Bottom of the recursion.}
Sort edges by nonincreasing coefficient and merge components when an edge joins distinct components. Shift the prices of one component so each accepted edge is tight. A rejected edge has a path of accepted edges of at least its coefficient. Its weighted residual is bounded by the sum of the weighted residuals of any competitor on the resulting fundamental cycle, by cancellation of price differences. Summing gives a factor at most the number of edges. For the direction, test the fundamental cuts of the forest. Each cut has capacity at most the number of edges times the coefficient of its defining tree edge. Expanding any \(z\) in subtree indicators with coefficients equal to the tree differences proves the same factor, since constants on components have zero gain. The implementation can compute each candidate by repeating the component construction with a unit cost vector. If \(s\) is one plus the lengths of the arc list and the gain list, insertion sorting costs at most \(98s^2+56s+7\), and the entire calculation at most \(1600s^3\) by \code{Tree.P.solve\_time}. This supplies a finite base for both parts of Lemma~\ref{lem:lift}.

\section{Protecting the price against future deletions}\label{sec:construction}

This section constructs \eqref{eq:robust}. The key difficulty is to choose the exceptions before knowing either the deleted edges or the size of the best remaining residual. A single auxiliary price that works for every truncation threshold provides a starting scale.

For \(t>0\) let \(\rho_t(r)=\min(t,|r|)\). It is subadditive. On a unit-coefficient graph with oriented costs \(d\), write \(E_t(x)=\sum_e\rho_t(d_e-(Bx)_e)\). We first state the static guarantee, whose graph construction is described in Section~\ref{sec:graphs}.

\begin{lemma}[Simultaneous truncation]\label{lem:all}
For the admissible size parameters and a unit graph of size at most \(M^5\), the static routine constructs one price \(f\) and has an integer loss bound \(A\ge1\) depending only on the size parameters, such that
\[
 E_t(f)\le A E_t(x)\quad\text{for every }x\text{ and every }t>0.
\]
The program takes neither \(x\) nor \(t\) as input.
\end{lemma}

\subsection{From simultaneous truncation to a residual quantile}\label{sec:quantile}

The fitting problem in \cite[Lemma~5.4]{Matoya} has a graph interpretation. There are \(s\) pairs of columns, one red and one blue per pair. Prices are \emph{aligned} when all bases in the current family have the same total price. A \emph{flat} correction assigns one value to each class of equal prices. Make these classes vertices. For pair \(i\) with weight \(d_i\), orient an edge from its red class to its blue class. Then \((Bx)_i=x_{\rm red(i)}-x_{\rm blue(i)}\) is exactly the correction \((\partial x)_i\) in that paper, including zero when the classes coincide. Write
\[
 \mathcal N(x,t)=\#\{e:|d_e-(Bx)_e|>t\}.
\]
For aligned prices and integers \(0\le k\le s\) and \(j\ge0\) with \(3s\le 2^j\), the earlier lemma returns a flat correction \(v\) and a threshold \(\lambda\ge0\) such that
\[
 \mathcal N(v,\lambda)\le 1500jk,\qquad
 \lambda>0\ \Longrightarrow\
 \mathcal N\big(x,\lambda/(4s+2)\big)>k\quad\text{for every flat }x .
\]

Now take a unit graph with \(s\) edges satisfying Lemma~\ref{lem:all}. For any integer \(k\ge0\), set \(H=A(k+1)\). Put the \(H\) largest absolute residuals of \(f\) aside as \(F_1\), or take all edges if fewer exist. Let \(\Theta\) be the largest remaining absolute residual, defaulting to zero. Then
\[
 \mathcal N(f,\Theta)\le H,\qquad
 \Theta>0\ \Longrightarrow\
 \mathcal N\big(x,\Theta/(4s+2)\big)>k\quad\text{for every vertex price }x .
\]
The first count follows from the strict inequality in \(\mathcal N\), even with ties. For the second, suppose \(\Theta>0\). At least \(H+1\) residuals of \(f\) have magnitude \emph{at least} \(\Theta\). Since Lemma~\ref{lem:all} holds at every threshold, we may use the threshold chosen from \(f\) itself. For every \(x\) and every set \(S\) of at most \(k\) edges,
\[
 (H+1)\Theta\le E_\Theta(f)\le A E_\Theta(x)
 \le A\left(k\Theta+\sum_{e\notin S}|d_e-(Bx)_e|\right).
\]
Subtracting \(Ak\Theta\) and dividing by \(A\) shows that the sum outside \(S\) is at least \((1+1/A)\Theta\). If at most \(k\) residuals of \(x\) exceeded \(\Theta/(4s+2)\) in magnitude, taking them as \(S\) would bound that sum by \(s\Theta/(4s+2)<\Theta\), a contradiction.

Thus one price \(f\) supplies a quantile for every budget \(k\). We chose \(4s+2\) to match \cite[Lemma~5.4]{Matoya}. Any denominator greater than \(s\) suffices here. The exception allowance changes from \(1500jk\) to \(A(k+1)\). The earlier bounds on correction magnitude and running time require separate arguments.

\paragraph{Choosing a scale for future deletions.}
Let \(N\) bound the number of vertices plus edges at the start of a period, where \(1\le k\le N\le M^2\) and \(M^{-5}\le w_e\le M^3\). These conditions hold at every level passing the size tests. Apply the preceding construction to \(d=c\) with unit coefficients and write \(\bar p=f\). For any deletion set \(S\) in \eqref{eq:robust} and comparison price \(x\), set \(D_*=D_S(x)\). The same sum outside \(S\) now gives
\[
 \Theta\le \sum_{e\notin S}|c_e-(Bx)_e|\le M^5D_* .
\]
This also holds when \(\Theta=0\). The baseline candidate \((\bar p,F_1)\) costs at most \(M^5\Theta\), by the bounds on \(N\) and \(w\). This suffices whenever \(D_*\ge M^5\Theta\), including \(\Theta=0\).

In the other case the program tries all
\begin{equation}\label{eq:trials}
 T_i=2^i\Theta/M^7,\qquad 0\le i\le12L.
\end{equation}
The first satisfies \(kT_0\le D_*\), and the last satisfies \(kT_{12L}\ge D_*\). Thus some \(T\) in the list has \(D_*\le kT\le2D_*\). Neither the comparison cost nor the appropriate index is given to the program. All further calculations in this section use \(E_{\rm start}\setminus F_1\) and \(d=c-B\bar p\), so \(|d_e|\le\Theta\).

\subsection{Combining different truncation thresholds}

Fix a trial \(T\). With \(r_e(p)=d_e-(Bp)_e\), \(\lambda_e=w_e/T\) and \(\alpha_e(t)=\min(\lambda_e,1/t)\), define
\[
 \begin{aligned}
 F(p)&=\sum_e \min(1,\lambda_e|r_e(p)|),\\
 F_t(p)&=\sum_e\min(1,\alpha_e(t)|r_e(p)|),&
 U_t(p)&=\sum_e\alpha_e(t)\rho_t(r_e(p)).
 \end{aligned}
\]
Then \(U_t\le F_t\le F\). Halve \(t\) from \(M^5T\) to \(T/M^3\). Initially \(F_t=U_t\), and finally \(F_t=F\).

For each \(t\), set \(a_e=t\alpha_e(t)\le1\) and \(\nu=k/N\). Replace edge \(e\) by \(\lceil a_e/\nu\rceil\) parallel unit edges with the same cost. The multiplicity is computed by repeated increments with a limit of \(\lfloor N/k\rfloor+1\). The new size is at most \(N+N^2/k\le M^5\). Lemma~\ref{lem:all}, multiplied by \(\nu/t\), gives a price \(f\) satisfying
\begin{equation}\label{eq:unit}
 U_t(f)\le A\big(U_t(y)+k\big)\qquad\text{for all }y.
\end{equation}
Rounding the multiplicities up adds at most \(\nu\) per edge. We can sort the prices, move the minimum to zero and shorten any consecutive gap larger than \(\Theta\) to \(\Theta\). A changed price difference keeps its sign and remains at least \(\Theta\) in absolute value, so no absolute residual increases. This bounds the price range for subsequent grid searches.

Adopt \(f\) at the first scale. At each later scale, denote the previous price by \(p\). For one common shift \(0\le\xi<2t\), set
\begin{equation}\label{eq:grid}
 p^+_v=f_v+2t\left\lfloor\frac{p_v-f_v+\xi}{2t}\right\rfloor .
\end{equation}

\begin{lemma}[Common shift]\label{lem:shift}
One can choose \(\xi\) deterministically so that
\[
 F_t(p^+)\le F_{2t}(p)+2U_t(f).
\]
\end{lemma}
\begin{proof}
Partition \([0,2t)\) at the values of \(\xi\) where a vertex changes its rounded multiple. Use the interval lengths divided by \(2t\) as weights in a finite average. On one edge let \(r=r_e(p)\), \(z=r_e(f)\) and \(Y=(B(p^+-f))_e\). The mean of each rounded correction is the original correction, by separating its quotient and remainder at spacing \(2t\). Since the same shift is used at both ends, \(Y\) is one of the two adjacent multiples of \(2t\) bracketing \(z-r\). Hence \(\mathbb E|Y|=|z-r|\), \(|Y-(z-r)|<2t\), and a nonzero \(Y\) has magnitude at least \(2t\).

Put \(a=\alpha_e(t)\), \(b=\alpha_e(2t)\). Either \(a=b\) or \(2tb=1\). If \(b|r|\ge1\), the old term already pays for the entire new term. Otherwise, for \(|z|<t\) the inequality
\[
 \min(1,a|z-Y|)\le a|z|+b|Y|
\]
follows by the triangle inequality when \(a=b\), and by the size of a nonzero \(Y\) when \(2tb=1\). Its mean is at most \(b|r|+2a|z|\). For \(|z|\ge t\), use \(|z-Y|\le|r|+2t\) if \(a=b\), and \(1\le2ta\) otherwise. In both cases the increase is at most \(2a\rho_t(z)\) on average. Summing proves the claim for at least one interval.

To find it, sort the change points, sweep them in order, and update the terms incident to the changing vertices, grouping equal points. Each edge is updated at most once per endpoint. The left endpoint of a best interval suffices. The floor in \eqref{eq:grid} is found by scalar comparisons in a bounded range. In particular the compressed prices are at most \(M^2\Theta\), each new correction changes a price by at most \(2t\), and \eqref{eq:trials} bounds the ratio of the largest to the smallest spacing by a power of \(M\).
\end{proof}

\begin{proposition}[Protected price]\label{prop:protected}
Let \(a_*=3(1+16L)A\). The routine returns a pair satisfying \eqref{eq:robust} with
\(A_0=2a_*\) and \(|F_0|\le(2A+a_*)k\).
\end{proposition}
\begin{proof}
By \eqref{eq:unit} at the first scale and Lemma~\ref{lem:shift} at the next \(8L\) scales, the last price \(p\) satisfies
\[
 F(p)\le (1+16L)A\big(F(y)+k\big)
\]
for every \(y\). Crucially, the coefficient on the old objective in Lemma~\ref{lem:shift} is one. At the trial bracketing \(D_*/k\), use \(y=x-\bar p\). At most \(k\) deleted edges contribute one each, and the rest contribute at most \(D_*/T\le k\). Thus \(F(p)\le a_* k\). Mark every saturated edge \(w_e|r_e(p)|\ge T\) as exceptional in addition to \(F_1\). There are at most \(a_* k\) new exceptions, and the unsaturated contribution to the actual cost of \(\bar p+p\) is at most \(T a_*k\le 2a_*D_*\).

Return a cheapest candidate meeting the size limit, including the baseline in the comparison. The same selected candidate works for each possible \(S,x\). If any such comparison has zero error, the baseline already has zero error.
\end{proof}

There are \(12L+1\) trials and \(8L+1\) scales. Their work consists of static unit solves on the copied edges, sorting, scans, and bounded grid calculations. The certified cost is bounded by a size-dependent factor times \(N^2/k\) in \code{Protect} and \code{Sizing}. Section~\ref{sec:time} accounts for this factor. At no point is the number of trials proportional to the number of digits of an input cost.

\section{Constructing the static price and the refining tree}\label{sec:graphs}

Both constructions use expansion to control the error of replacing many vertex prices by a single price. We describe the common graph routines first, then derive the two estimates used in the recursion. In this section set
\[
 J=96,\qquad D=16J,\qquad U=2^{5+\lfloor L/D\rfloor},\qquad b_0=8L .
\]
We use \(P(L)\) for a polynomial with nonnegative coefficients that may change at each occurrence and whose degree can depend on the fixed depths. The losses and the costs per input item below are bounded by such polynomials times specified powers of \(U\). The fixed depths allow these estimates to be composed without changing the algorithm as \(L\) grows.

\subsection{Expansion certificates and their maintenance}\label{sec:maintain}

For an undirected multigraph on \(V\) and a nonnegative mass \(\mu\), expansion with inverse factor \(Q\) means
\begin{equation}\label{eq:expansion}
 \min(\mu(S),\mu(V\setminus S))\le Q\,|\partial S|
 \qquad(S\subseteq V).
\end{equation}
Parallel copies count separately. For edge capacities, replace the cardinality by the cut capacity. Two consequences of the unit graph routines will be used below.

\begin{proposition}[Partition guarantees]\label{prop:partition}
Under the numerical tests of Section~\ref{sec:time}, the following guarantees hold with the same width \(U\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item A static unit graph with \(m_1\) edges can be partitioned into parts so that at most \(m_1/U\) edges cross parts. In a part \(X\), the internal graph satisfies \eqref{eq:expansion} with \(Q\le P(L)U\) for a mass dominating the incident degrees plus \(U\) times the external degrees.
\item The dynamic version permits additional vertex mass, deletions and refinement of input vertices. It maintains expansion upon completion of each update, by splitting parts. If \(p\) unit copies have entered a layer, \(c\) of them have appeared across its partition and \(w\) is its accumulated edit work, the layer with padding as in Section~\ref{sec:weighted} satisfies
\begin{align}
 w &\le(b_0+1)(24UN+12p+16Uc),\nonumber\\
 R_{\rm cut}\,c&\le 2b_0 w,\qquad
 R_{\rm cut}=16384(b_0+1)^3U .\label{eq:account}
\end{align}
Here copies still present and copies subsequently deleted are both counted. The bound assumes \(p\le2UN\). The unweighted routines have a cost per charged unit at most \(P(L)U^3\).
\end{enumerate}
\end{proposition}

\paragraph{Construction and proof of the guarantees.}
We give the principal invariants of the formal proof. The routing, cut selection, and maintenance arguments are developed in \code{Route}, \code{Cut}, \code{Game}, \code{Repair}, \code{Panel}, \code{Shard}, \code{Block} and \code{Layer}. They also account for intermediate states in which an expansion certificate is being repaired.

\smallskip
\noindent\emph{Routing or a cut.}
An integral unit of supply seeks an unused receiving slot. Search along residual arcs with bounded labels and a cursor at each vertex. A successful path consumes a slot. A failed admissible search raises a label or retreats. On every relabel the affected row can be rescanned, and between relabels a cell passed by the cursor is paid for once. The resulting charge is bounded by the sum of the row lengths times the height bound, with separate allowances for path operations. Decomposing the final integral transport into walks charges each used arc occurrence. The procedures keep endpoint labels so that each routed pair has a definite oriented walk.

Here is the cut argument that sets the height. If a supply and a slot are still separated, forward and reverse residual searches have disjoint balls up to the tested radii. Choose a side with final mass at most half. Suppose the degree at a vertex is at most \(D_1\) times its mass. The residual capacity estimates in \code{Cut/Residual.lean} imply that, unless the algorithm finds a set with \(R_{\rm cut}|\partial S|<\mu(S)\), a layer of this search increases the mass by at least a \(1/(4D_1R_{\rm cut})\) fraction. Indeed the net flow across the boundary is bounded by supply or receiving mass, and the remaining outgoing capacity must enter the next layer. The capacity parameter reserves at least half of the boundary for this argument. After \(4D_1R_{\rm cut}\) layers the mass at least doubles. A total mass less than \(2^{b_0}\) permits fewer than \(b_0\) such doublings from a positive integer mass. The same argument with a specified limit on unmatched units gives the version that allows a small deficit. Sparse sides are located by scanning the layers and their incident entries.

\smallskip
\noindent\emph{Forcing expansion.}
On an even vertex set \(V\), a deterministic cut player requests a bisection and receives a perfect matching across it. Its implementation, following the cut--matching approach of \cite{CutGame}, uses \(21b_0+1\) responses when \(|V|<2^{b_0}\). At depth \(j\) the input size limit is \(U^{j+2}\). At the bottom, pairs of groups are linked in binary coordinate directions. At higher levels a trial runs the smaller game within groups and connects groups by routed matchings. Failed routings expose sparse sides. The procedure removes such sides temporarily until it has a sufficiently balanced sparse cut or an embedded expanding graph on a large subset. In the latter case the final bisections attach the omitted vertices and compensate for missing links. Each routed link charges only its occurrences on the underlying walks. Thus if an auxiliary cut has \(a\) realized links crossing it and congestion is \(C_1\), the underlying cut has at least \(a/C_1\) edges. This is the reason for keeping congestion and total routing work as separate bounds.

For clarity, the round count can be checked without storing a probability matrix in the algorithm. Begin with a unit mass at each vertex and, for the proof, average the two distributions at the endpoints of each new matched pair. For a cut \(S\), the total mass on the wrong side is at most the number of earlier matching edges crossing \(S\). Define
\[
 f_0(x)=0,\qquad f_{i+1}(x)=\min(x,1/2)+f_i(2x)/2 .
\]
The sum \(\Psi\) of \(f_{2b_0}\) over all entries of all distributions is at most \(2b_0|V|\), since \(f_i(x)\le ix\). If \(a\) new matching edges cross \(S\) and the old misplaced mass is \(e\), the scalar averaging inequality gives
\[
 \Psi_{\rm new}-\Psi_{\rm old}\ge a/2-4e/3 .
\]
One proof expands \(f_i(x)=\sum_{r=1}^i\min(x,2^{-r})\). Concavity gives nonnegative gain on every pair. For a crossing pair with entries \(x,y\), the gain at a coordinate is at least \((x+y)/3-4y/3-2^{-i-1}\), and also the bound with \(x,y\) exchanged, by splitting at the dyadic interval containing the larger entry. Select the inequality charging the entry on the wrong side and sum over the coordinates. The two distributions have mass two in total, and \(|V|2^{-2b_0-1}\le1/8\). This gives the displayed bound, as formalized in \code{Game/Scalar.lean} and \code{Game/Gain.lean}.

In an ordinary round the chosen side has between \(|V|/4\) and \(|V|/2\) vertices and old boundary at most \(|V|/100\). Padding the side to a bisection forces \(a\ge |V|/4\). The potential increases by more than \(|V|/10\), so fewer than \(20b_0\) ordinary rounds occur. The finishing argument in \code{Game/Finish.lean} accounts for the remaining rounds. More precisely, with \(r=21b_0+1\), \(h=3200rb_0\), and \(j_0=16r(3200h+1)b_0\), the inverse expansion bound for the full game is \(4j_0^{8D+1}\). The depth \(8D\) is fixed, so this is polynomial in \(L\). Recursive proposals and the routed matching responses are charged separately.

\smallskip
\noindent\emph{Repair after changes.}
For a part, let \(\mathcal W\) be a multiset of routed pairs and \(r_v\) an integer deficit. A certificate has congestion \(C_1\), a degree bound including the deficit, and the following inequality for every light side of the reference mass,
\begin{equation}\label{eq:repair}
 \mu(S)\le a\left(|\partial_{\mathcal W} S|+\sum_{v\in S}r_v\right).
\end{equation}
Only a deficit inside \(S\) is charged. A broken walk can be removed by giving its endpoints the missing units. For any affected crossing pair, one such unit lies on the specified side. Conversely, routing missing units to available slots rebuilds a certificate or returns a sparse cut. When the deficit is zero, each crossing walk uses a boundary edge, so \eqref{eq:repair} gives inverse expansion \(aC_1\) for the smaller mass, choosing the side light in the reference measure. The game constructs the top certificate on copies of vertices. Lower certificates handle its missing units. The formal loss at depth \(j\) is \(2^j\) times the game loss, and congestion is bounded by the per-route capacity times \(r+j\). The capacity costs one factor \(U\) times a polynomial.

The implementation keeps a stack of \(8D+1\) certificates. At position \(i\), counted from the bottom, the scale is \(s_i=\min(\text{part size},U^i)\). A repair is required when \(s_i\le B_1 d_i\), where \(d_i\) is the missing count and \(B_1\) is the margin in \code{Repair/Level.lean}. Inspect the highest such level. A successful repair there installs a count \(d'\) with \(8B_1 d'\le s_i\) at that level and all lower positions. The credit
\(\sum_i2^i d_i\) strictly decreases, since the new contribution below and including \(i\) is less than \(2^{i+1}d'\) when \(d'>0\), and vanishes otherwise. Its decrease times \(8B_1\) pays for work proportional to \(s_i+1\). A repair that produces a sparse side pays by its volume instead. With no repair required, the scale-one level has zero missing count. This proves termination and explains the amortized bound even for a long sequence of deletions. The routine updates the records of damaged walks by incidences. Copying the whole stack of walks on each change would invalidate the charge.

\smallskip
\noindent\emph{Splitting and accounting.}
Retain the old name on the larger part and enumerate the smaller part. A unit of mass transferred to a smaller part loses at least one binary size level. When mass is also added, the potential \(\sum_X\sum_{i=1}^{\mu(X)}\lfloor\log_2 i\rfloor\) increases by at most \(b_0\) per added unit. On splitting, the term for unit \(i\) of a nonlargest part previously had index at least \(2i\), so the potential pays for its transfer. Every new boundary edge comes from a sparse split. Multiplying its count by \(R_{\rm cut}\) bounds it by the transferred volume. The static form gives \(R_{\rm cut}m_{\rm out}\le8b_0m_1\) in \code{Pricing.Setup.decrease}. This proves (a).

The dynamic accounting must also pay for newly exposed edges, changes of quotient vertices and the extra mass reserved for external incidences. The inequalities of \code{Layer.Account} charge at most \(24UN\) for initialization and padding, \(12p\) for input copies and \(16Uc\) for boundary changes, with at most \(b_0+1\) size levels. The splitting potential gives \(R_{\rm cut}c\le2b_0w\). These are \eqref{eq:account} after dropping nonnegative balances. Substitution of \(p\le2UN\) and \(R_{\rm cut}\ge256b_0(b_0+1)U\) yields \(c\le N\) and \(w\le100(b_0+1)UN\). The elementary edit rates use the charged stack repairs, indexed lists of endpoints and bounded-depth dictionaries. Their bounds are collected in \code{Growth/Repair.lean}. This establishes the stated layer guarantees. \hfill\(\square\)

\subsection{A price for all truncation thresholds}\label{sec:static}

We prove Lemma~\ref{lem:all}. First consider an expanding graph with internal edge capacities \(\beta_e\), vertex mass \(\mu\) and inverse expansion \(Q\). Let \(p\) minimize \(\sum_e\beta_e|d_e-(Bp)_e|\), take any comparison price \(x\), and choose a weighted median \(m\) of \(p-x\). Then
\begin{equation}\label{eq:median}
 \sum_v\mu_v\rho_t(p_v-x_v-m)\le
 4Q\sum_e\beta_e\rho_t(d_e-(Bx)_e).
\end{equation}
To see this, clip \(p-x-m\) to \([-t,t]\), obtaining \(h\). On an edge let \(s=(B(p-x))_e\), \(u=(Bh)_e\), \(r=d_e-(Bx)_e\). Monotonicity and the Lipschitz bound of clipping place \(u\) between \(0\) and \(s\). Thus
\[
 |r-s|-|r-s+u|\ge |u|-2\min(|u|,|r|).
\]
The weighted sum on the left is nonpositive by comparing \(p\) with \(p-h\). Since \(|u|\le 2t\), we obtain \(\sum_e\beta_e |(Bh)_e|\le 4\sum_e\beta_e\rho_t(r)\). Sum the cut inequalities for the level sets of \(h\), multiplying by the gaps between consecutive distinct values. The weighted median of \(h\) is zero, so the smaller mass integrates to \(\sum_v\mu_v|h_v|\), while each edge is counted for exactly its absolute difference. This proves \eqref{eq:median}.

\paragraph{Exact minimization on a small quotient.}
Orient parallel records consistently, negating the reversed costs. Replace each parallel class by its median cost with capacity equal to its multiplicity. At least half the original costs are as far from any fixed price difference as the median is, so the comparison error after aggregation is at most doubled at every threshold. Cut capacities are unchanged. The small routine finds a circulation \(y\) with \(-\beta_e\le y_e\le\beta_e\) and prices such that a positive residual forces \(y_e=\beta_e\), and a negative one forces \(y_e=-\beta_e\). The certificate is exact, since
\[
 \sum_e\beta_e |d_e-(Bp)_e|=y^\T d=y^\T(d-Bx)
 \le\sum_e\beta_e |d_e-(Bx)_e| .
\]
It processes the integer \emph{multiplicities} by digits. Doubling a feasible circulation retains its price inequalities on the doubled network. Introducing one more capacity unit on an arc requires a residual search to close a profitable cycle or restore the price inequalities. For \(a\) aggregated arcs and \(b'\) capacity digits the charged bound in \code{Circulation/Time.lean} is
\[
 b'\big((S(b',a)+100)a+(382b'+250)a+140\big)+40,
\]
where \(S\) is the residual search bound. There are at most \(2a+1\) passes, each scanning the \(a\) records with at most \(2a+1\) visited vertices. With index depth \(b'\) this gives \(S=O((b'+a+1)(a+1)^2)\). No operation extracts digits from the real costs.

\paragraph{From an expanding part to a small quotient.}
Make copies of vertices according to the part's integer masses and play the bisection game on the copies. A response is routed through the internal graph. Expansion allows full routing with congestion bounded by a polynomial in \(L\) times \(U\), by the two-ball argument of Section~\ref{sec:maintain}. Give an auxiliary edge the signed sum of costs along its walk. For every comparison price, differences telescope along the walk. Subadditivity of \(\rho_t\) bounds the total truncated error on the auxiliary graph by congestion times the original error. The union of responses has degree at most \(21b_0+1\).

For a bounded-degree auxiliary graph, partition the vertices into groups of even size and play the smaller games with simultaneous routings. Recurse on each group. To align the resulting prices \(p^0\), contract the groups and give each surviving edge cost \(d_e-(Bp^0)_e\). A cut of the quotient lifts to the same cut of the original graph, with group cardinalities as masses. If \(m_i\) are the comparison offsets on the groups and
\[
 D_0=\sum_i\sum_{v\in X_i}\rho_t(p^0_v-x_v-m_i),
\]
use \(-m_i\) as a quotient competitor. Its error is at most \(E_t(x)+\Delta_0 D_0\), where \(\Delta_0\) is the degree bound. Apply \eqref{eq:median} on the aggregated quotient. The corrected price has vertex error up to one offset bounded by
\(D_0+8Q(E_t(x)+\Delta_0D_0)\).
Here both the inverse expansion and the routing congestion for the bounded-degree graphs are polynomial in \(L\). At recursion depth \(j\) the size limit is \(2U^j\). For \(j>0\) there are at most \(U\) groups, each of size at most \(2U^{j-1}\). Their sizes sum to the parent size. Hence the quotient has at most \(U^2\) aggregated arcs and its fourth-power charge contributes at most \(P(L)U^8\) per parent. The depth is fixed. Taking medians of the copy prices returns to the original vertices. The resulting part estimate has the form
\begin{equation}\label{eq:part}
 \sum_{v\in X}\mu_v\rho_t(p_v-x_v-m_X)\le H\,E_t^X(x),
 \qquad H\le P(L)U,
\end{equation}
where \(E_t^X\) counts internal edges. The costs for forming and aligning the auxiliary graphs are bounded in \code{Growth/Game.lean} and \code{Growth/Prices.lean}.

\paragraph{Contraction across parts.}
Fix the internal edges of each part using its price. Subtract the price differences on the crossing edges and contract. The offsets of \eqref{eq:part} again give a comparison on the quotient. Internal error is at most \((1+H)E_t(x)\). For the external edges each endpoint error is charged only its external degree, which is at most \(\mu_v/U\). Thus the comparison error passed up is at most \((1+H/U)E_t(x)\). An integer upper bound for successive losses is
\[
 A^{\rm static}_{j+1}=1+H+A^{\rm static}_j(2+\lfloor H/U\rfloor),\qquad A_0^{\rm static}=1 .
\]
Each contraction leaves at most \(1/U\) of the edges, and \(U^{5D}>M^5\). With \(5D\) layers the last graph is empty. The multiplier on the preceding loss is polynomial in \(L\), so the full loss is at most \(P(L)U\). This proves Lemma~\ref{lem:all}. The calculation constructs one price, independent of the threshold used in the proof. \hfill\(\square\)

\subsection{The weighted refining tree}\label{sec:weighted}

To apply the unit procedures to \(H\) in \eqref{eq:extension}, at layer \(i\) use
\[
 \tau_i=\frac{M^5}{NU^i},\qquad n_i(e)=\left\lfloor w_e/\tau_i\right\rfloor
\]
unit copies of each edge whose endpoints have different current names. A copy number is obtained by a bounded binary search. A part contracts to the next layer. When a lower part splits, a formerly internal edge can enter the next layer, so the budgets count every version exposed during the period.

The total initial capacity is at most \(M^5\), giving at most \(N\) unit copies at layer zero. Since \(n_{i+1}(e)<U(n_i(e)+1)\), the bound \(c\le N\) derived from \eqref{eq:account}, together with at most \(N\) distinct underlying records, gives the next input bound \(2UN\). Edges with zero copies are included in this reasoning. At depth \(14D\), \(U^{14D}>M^{14}\) and the size test ensures \(U^{14D}>(2U+1)M^{10}\). Even the least capacity \(M^{-5}\) then needs more than \(2UN\) copies. No active edge can remain there. Consequently adjoining an artificial common root costs zero variation.

For a current quotient vertex \(v\), let \(P_v\) sum \(1+\deg_{H_{\rm initial}}(u)\) over original vertices \(u\) with that name. The mass used in the median argument dominates
\[
 \mu_v=U P_v+\deg_{\rm copies}(v)+U\deg_{\rm external\ copies}(v).
\]
The padding \(UP_v\) covers the error of rounding down, since each missing fractional copy is below one. In particular \(\tau_i\mu_v\) dominates the actual weighted degree, and \(\tau_i\mu_v/U\) dominates the external degree. Choose a weighted median in each new part. The level-set proof used for \eqref{eq:median} bounds the cost of the tree edges at that height by \(Q_1D_i\), where \(D_i\) is the current weighted variation and \(Q_1\le P(L)U\) is one plus the inverse expansion bound. The triangle inequality on edges reaching the next layer gives
\[
 D_{i+1}\le (1+Q_1/U)D_i .
\]
Thus the integer recurrence \(\chi_0=0\), \(\chi_{i+1}=Q_1+(2+\lfloor Q_1/U\rfloor)\chi_i\) bounds \eqref{eq:extension} by \(\chi_{14D}\le P(L)U\). This argument takes place on the actual weighted cuts even when a layer uses zero copies of a particular edge. The representation, edit lists and cost inequalities are proved by \code{Ruler.open\_tree}, \code{Ruler.Valid.remove} and \code{Ruler.Valid.result}.

\section{Applying an update without scanning the graph}\label{sec:updates}

A query has two outputs of different kinds. The few numbers \(\Gamma,g^\T d,J_d\) suffice to choose and normalize the direction. To implement the corresponding addition we also need to find which edges can no longer keep their old coefficients. Even an implicitly specified direction can change every scale.

\subsection{Representing signed additions}

Use a pair \((x,a)\) to represent a signed contribution and its absolute mass before cancellation. A single input \(z\) gives \((z,|z|)\). Addition is componentwise and multiplication by \(v\) sends \((x,a)\) to \((vx,|v|a)\). Thus \(|x|\le a\) is preserved. By \eqref{eq:columns} the total weighted mass cannot increase in a lift from the child. A price lift adds the ordinary residual \(r_0\) of mass at most \(R_0\). A local direction charges its two cuts separately, using \(a_X+t_X\). Induction, followed by the normalization in Algorithm~2, gives a collection of messages with
\begin{equation}\label{eq:message}
 \sum_i x_{ei}=\Delta_e,\qquad |x_{ei}|\le a_{ei},\qquad
 \sum_e w_e\sum_i a_{ei}\le\eta .
\end{equation}
The implementation uses exact field quotients here. The difference between the net addition and the target is zero. This is stronger than the tolerance in the general update lemma.

The matrix identity \eqref{eq:columns} describes a bounded number of signed inputs per output. At each height an ordinary edge can receive contributions from the parts of its two endpoints, for both current and saved partitions. Terms with equal owners cancel before a connection is installed. Put \(h_0=14D+1\) and \(b_1=4h_0+1\). This many entries suffice for a row, including the exceptional case. There are 16 dynamic levels. A choice of one input position at every level yields a forest in which a node has at most one parent. The fixed collection of \(F=b_1^{16}\) choices is large but independent of the input. An addition commencing below the full depth is assigned to the corresponding choices by the message decomposition in \code{Forest/Family.lean}. The proof there checks the sum over choices, including direct inputs. This decomposition gives the index \(i\) in \eqref{eq:message}.

In one forest a link to a parent with current pair \((x,a)\) stores a nonzero multiplier \(v\) and two offsets \((b,c)\). The child reads \((vx+b,|v|a+c)\). When moving a child with readout \((y,d)\) to a new parent, use offsets
\[
 b=y-vx,\qquad c=d-|v|a .
\]
Past additions are unchanged. Only future increments follow the new link. This simple identity allows an entire period to end without visiting all original edges to settle their past updates.

\subsection{Detection and the number of reports}

At its last reset an edge stores its exact scale \(s_e^0\), and its counters are zero. Let \(X_{ei},A_{ei}\) be the sums accumulated in forest \(i\) since that reset. Read the current scale as \(s_e^0+\sum_i X_{ei}\). After a pulse report exactly the live edges satisfying
\begin{equation}\label{eq:report}
 F w_e A_{ei}\ge\eta\quad\text{for at least one }i .
\end{equation}
In each forest, a leaf with threshold offset \(x=-\eta/(Fw_e)\) tests \(x+A_{ei}\ge0\). Moving this test up a link replaces \(x\) by \((x+c)/|v|\). A node needs only the maximum transformed offset and its witness among its children. Binary dictionaries store these maxima. A link edit or a leaf reset updates a bounded number of paths, of depth bounded by the index length times a fixed number of levels. To enumerate hits, remove a found leaf from a temporary persistent root and repeat until no maximum is nonnegative. The original root remains available for reading the actual increments. This costs the number of hits plus one root test, each times a polynomial in \(L\). Removing a leaf from the temporary collection also prevents a second report for the same edge.

\begin{lemma}[Reporting]\label{lem:reports}
The report rule and resets preserve \eqref{eq:coeff}. The number of reported edges, counted with multiplicity over \(j\) updates, is at most \(Fj\).
\end{lemma}
\begin{proof}
At reset, a surviving edge has \(A(s_e^0)\le M^4\). Bisection on \([0,8]\) for \(3+30L\) steps rounds \(1/A(s_e^0)\) down to a multiple of \(M^{-30}\), at a cost at most \(92(3+30L)+24\) for the grid routine. This yields
\[
 |w_e A(s_e^0)-1|\le M^{-26}\le\eta,\qquad
 \tfrac12 M^{-4}\le w_e\le5 .
\]
The initial value \(1\) also satisfies these inequalities. An unreported edge has \(w_e|s_e-s_e^0|\le w_e\sum_i A_{ei}<\eta\). Since \(A\) is 1-Lipschitz, \(|w_eA(s_e)-1|\le2\eta\). Division by \(w_e A(s_e)\ge1-2\eta\) gives
\(\abs{u_e-w_e}/w_e\le2\eta/(1-2\eta)\le\varepsilon\).

Let \(W_j=\sum_e w_e\sum_i A_{ei}\) after the resets of step \(j\). The incoming mass is at most \(\eta\), and each distinct hit removes at least \(\eta/F\). Every changed coefficient multiplies a zero counter after the reset. Thus if \(r_j\) is the cumulative number of hits,
\[
 r_j\eta+F W_j\le Fj\eta .
\]
Nonnegativity of \(W_j\) proves the bound. This is an amortized count. One update may report many edges.
\end{proof}

\subsection{Changes passed to the child}

The gain \(g\) changes when an edge is deleted or its coefficient changes. At the root it is convenient to store \(b\) via the first feasible matching. This matching need not itself survive. Another perfect matching survives by Proposition~\ref{prop:protect}, which is enough to justify the gain representation at the next query. A change in one edge affects only two endpoint contributions. For each saved set maintain \(g(\widehat X)\). Formula \eqref{eq:lift} adds this sum to the child vertex \(X\) and subtracts it at its parent, with the total gain at the root. The local direction numerator is \(g(X)-g(\widehat X)\). These formulas allow point changes of the gain independently of edge edits. A point change does not end a period.

There are at most \(2(|F_0|+k)\) marks in one period. At a fixed height, a split that transfers an already marked vertex can be charged to that vertex's change of part. Giving the larger side the old name bounds such transfers by the binary size potential of Section~\ref{sec:maintain}. New marks and their affected saved sets are handled when the marks appear. Between such events a capacity refresh with \(2a_X<t_X\) more than halves the old positive value. Since positive saved capacities lie between \(M^{-5}\) and \(M^5\), at most \(10L+1\) decreases are possible in a sequence of these refreshes. Thus the number of child edge changes can be charged to the exceptions and insertions times a polynomial in \(L\). The larger amount of local work on ordinary edges is paid from the parent structure. This distinction is used in the time recurrence.

Each stage implements initialization, clearing, deletion, insertion, point change and query. It records new wiring instructions by prepending a list \(u\) to the old log. The predicate \code{Stage.Done} includes
\begin{equation}\label{eq:stage}
 t+|u|+v_{\rm new}\le v_{\rm old}+\text{operation allowance},
\end{equation}
where \(v\) is a nonnegative proof balance. The cost \(t\) is the evaluation time of the procedure. Initialization supplies the initial balance. A query pays for the length of its output message list as well as the time to compute it. Replaying just the added prefix avoids repeatedly reading the old log. During a batch of changes the gain need not be represented at every intermediate instant. All changes, including rewiring, are applied before the next query. The induction in \code{Engine/Loop.lean} combines \eqref{eq:stage} with Lemma~\ref{lem:reports} and Proposition~\ref{prop:protect}.

\section{Uniform operation bound}\label{sec:time}

The auxiliary routines have fixed depths. To keep track of powers of \(U\) while retaining explicit slack for powers of \(L\), define
\[
 f\in\bnd_k \quad\Longleftrightarrow\quad
 \exists a\in\mathbb N\ \forall L,\quad
 f(L)\le(L+2)^a U^k .
\]
A sum uses the larger exponent, a product adds exponents, and division by \(U^j\) with integer rounding down removes \(j\) when the original exponent is at least \(j\). Adding one covers rounding up. These bounds apply to the numerical allowances. Their soundness as bounds on executions is used only when the associated hypotheses have been checked.

\subsection{The recurrence for a stage}

For a stage with \(r+1\) levels remaining, the child has \(r\) levels and the period is \(k=U^{Jr}\). The top edge limit is \(M\). If the current edge limit is \(m_1\), use \(N=3m_1+k+1\), allowing for endpoints, insertions and a spare vertex. By Proposition~\ref{prop:protected} the initial exception bound is \(I=(2A+a_*)k\). The child edge limit is \((2h_0+1)(I+k)\). Every one of the at most \(I+k\) exceptional versions contributes at most two marked paths and one exceptional edge. The index length starts at \(128L\) and can be multiplied by four per level.

\begin{lemma}[Stage bounds]\label{lem:fees}
For \(r\) levels remaining the following exponents suffice. Loss is the common query factor. Each edit charge is amortized as in \eqref{eq:stage}.
\begin{center}
\begin{tabular}{@{}lc@{\hspace{2em}}lc@{}}
\toprule
Quantity & Exponent & Quantity & Exponent\\
\midrule
Edge limit and clearing & \(Jr+1\) & Loss & \(2r+1\)\\
Initialization & \(Jr+J+12+2r\) & Edge edit & \(2J+12+2r\)\\
Point change of gain & \(r\) & Query and message length & \(3\)\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
The edge limit follows down the recursion, since \(M<U^D\) and \(I+k\in\bnd_{Jr+1}\). For the other estimates use induction up the recursion. At the bottom the edge limit has exponent one, and the cubic calculation in Section~\ref{sec:oracle} has exponent three. A gain update takes a polynomial in the index length. At a synchronized query a represented gain vanishes at isolates. The bottom loss is bounded by the edge limit.

For the induction step, the protected loss and tree loss each have exponent one, so \eqref{eq:loss} adds at most two to the child loss exponent. Write \(s=J(r+1)+1\). The bound on \(N\) has exponent \(s\).
\begin{itemize}
\item The price construction has allowance \(\lfloor f(L)N^2/k\rfloor\), \(f\in\bnd_8\), by \code{Growth/Prices.lean}. The static pricing routine has linear dependence on its copied input size. The factor \(U^8\) covers the small quotient work, the routing and the scale trials. This term has exponent \(8+2s-Jr=Jr+2J+10\).
\item The refining tree has construction cost in \(\bnd_{s+4}\), since \eqref{eq:account} charges \(P(L)UN\) units and the rate has exponent three. Its amortized edit rate has exponent one after the initial balances are included. Multiplying local maintenance by a polynomial times one plus the child gain rate gives exponent \(r+1\) for a point change and at most \(s+4+r\) for this part of initialization.
\item Child edge notifications per charged mark have exponent zero. The local edge rate is bounded by three gain rates plus a polynomial times the child edit rate, giving exponent \(2J+12+2r\). Initial exceptions add the product of this rate and \(I\), of exponent \(2J+12+2r+Jr+1\). The child startup and all terms so far fit \(J(r+1)+J+12+2(r+1)\).
\item Clearing is linear in the current size limits times a polynomial in \(L\), plus child clearing. To pay for rebuilding, add to each edge edit
\[
 1+\left\lfloor\frac{T_{\rm launch}+2T_{\rm clear}+10000}{k}\right\rfloor .
\]
A full period pays for its successor. Subtracting \(Jr\) from the launch exponent gives exactly \(2J+12+2(r+1)\). Point changes do not consume the period. A query adds a polynomial in the address depth and fixed tree height to the child query allowance.
\end{itemize}
These recurrences are in \code{Epoch/Plan.lean}, with termination and credit accounting in \code{Roll} and exponent arithmetic in \code{Growth/Accounts.lean}.
\end{proof}

\subsection{Size tests and the cost of all updates}

At the root the loss belongs to \(\bnd_{33}\), so set \(K=U^{34}\). Before constructing the dynamic structures the program checks
\begin{equation}\label{eq:gate}
 5D\le L,\qquad 5b_1^{16}\le M,\qquad
 K\le M,\qquad \text{computed loss}\le K,\qquad N\le M^2
\end{equation}
with the last comparison at every internal level. The loss is evaluated by the bottom edge limit and \eqref{eq:loss}. These tests use sizes alone. The bound on \(b_1\) controls total capacity through the lifts. Positive capacities start above \(M^{-5}\), and a new positive tree capacity is a sum over a nonempty cut. The index lengths and the upper bounds on masses are therefore valid at every level. The implications from \eqref{eq:gate} to the local hypotheses are proved by \code{Gate.safe}.

All sufficiently large \(L\) pass. Indeed \(U\) eventually dominates any fixed polynomial in \(L\), so the computed loss is at most \(U^{34}\) eventually. Also \(U^D\le 2^{5D}M\). The size bounds, of exponent at most \(D+1<2D\), are eventually at most \(M^2\), and \(34<D\) gives \(K\le M\) eventually. The other two tests are immediate for large \(L\). This proves the assertion of \code{Gate.eventual}.

\begin{proposition}[Cost of the weighted reduction]\label{prop:time}
A constant \(B>0\) independent of the input bounds the cost \(T_0\) of the reduction on every feasible simple input by \(T_0^4\le B^4(m_0+1)^5\).
\end{proposition}
\begin{proof}
There are 16 levels. Lemma~\ref{lem:fees} gives exponent \(17J+44\) for initialization and \(2J+44\) for an edge edit. A reported edge requires at most two edits and four gain changes. Dictionary access, the grid computation and the fixed number of forests cost polynomial factors in \(L\). Using the length charge for messages and logs, we obtain
\begin{align*}
 \text{query rate}&\in\bnd_3,&
 \text{rate per report}&\in\bnd_{2J+44},\\
 N_{\rm step}&\in\bnd_{16J+136},&
 \text{final collection}&\in\bnd_{16J}.
\end{align*}
Here \(136=4\cdot34\) comes from \(K^4\) in Proposition~\ref{prop:protect}. Lemma~\ref{lem:reports} bounds the total number of reports by \(b_1^{16}N_{\rm step}\). Multiplying by the report rate gives \(18J+180\), which dominates all other exponents. The numerical tests, parameter construction and level selection also fit this exponent. Write \(T_{\rm dyn}(L)\) for this total upper bound.

For \(J=96\) we have \(D=1536\) and
\[
 4(18J+181)=7636<7680=5D.
\]
Absorb the polynomial into one additional power of \(U\). Since \(\log_2 U\le 5+L/D\), the strict inequality implies \(T_{\rm dyn}(L)^4\le M^5\) eventually. This slack is why no polylogarithmic factor survives in Theorem~\ref{thm:main}.

Let \(T_{\rm all}(L)\) use the dynamic estimate when the tests pass and \(1200(M+1)^3\) plus the test and level charges otherwise. Choose a proof threshold \(L_*\) beyond which the tests pass and the fourth-power estimate holds. Then for every \(L\),
\[
 T_{\rm all}(L)^4\le
 \left(1+\sum_{i<L_*}T_{\rm all}(i)^4\right)M^5 .
\]
The threshold and this sum occur only in the proof. The program starts at \(L=16\) and raises \(L\) by 16 until \(M\ge m_0+n_0\), paying also for the remaining bounded tests. Feasibility implies \(n_0\le2m_0\), so
\[
 m_0+n_0\le M\le65536(m_0+n_0+1)\le196608(m_0+1).
\]
Absorbing the fixed constants gives the claim.
\end{proof}

\subsection{Returning to the original instance}

For a simple feasible graph, \(m_0\le n_0^2\) and \(n_0\le 2m_0\). The integer estimate in \code{Driver.fourth} gives
\(T_0\le4B R(n_0,m_0)\).
For example, if \(m_0>0\) and \(d=\lfloor\sqrt{n_0}\rfloor\), then \(m_0+1\le(d+1)^4\), whence \((m_0+1)^{5/4}\le2m_0(d+1)\le4m_0d\). If \(m_0=0\) the additive constant suffices.

Both unweighted searches, simplification and the output map fit the same rate by Section~\ref{sec:model}. The mirror construction satisfies \(R(2n,4m)\le16R(n,m)\). Thus the full cost is at most \(C R(n,m)\), with \(C=17(4B+121000)+3000\) in \code{Driver.fast\_spec}. This proves the operation bound, including infeasible inputs. The parameter selection does not require a timer.

\begin{corollary}[Explicit adjacency lists]\label{cor:lists}
When both sides are supplied as lists of rows including empty rows for isolates, with complete records and the two concatenations permutations of one another, both objectives can be solved in \(O(1+n+m\sqrt n)\) operations.
\end{corollary}
\begin{proof}
The reader scans both sides, counts the rows and uses the left concatenation to define the ordering. A side of \(d\) rows and \(s\) records costs at most \(53d+38s+7\) for concatenation by summing the per-row charges. The whole reader takes at most \(68n+76m+40\) operations. Compose with Algorithm~1. The corollary has a separate Lean proof in \code{WeightedMatching/Adjacency.lean}.
\end{proof}

\section{Numerical size and the Lean proof}\label{sec:formal}

\subsection{Controlling intermediate rational values}

A bound on the number of arithmetic operations alone allows repeated squaring, with exponentially growing binary representations. We therefore certify a second property of the same program. The arithmetic trace records numeric constants, the arguments and results of arithmetic operations, comparison operands, indices used for array access and bounded-loop counters. It follows the branch, intermediate values and store returned by the evaluator. A reference operation creates no new scalar. Induction on the program, the scanned list or the remaining iteration count gives a trace length of at most \(3T\). The proof does not require the program to materialize that trace.

Write \(B_{\rm in}\) for the sum of the binary lengths of the two side sizes and, for each edge, its number, endpoints, absolute numerator, positive denominator and one sign bit. Zero uses one binary digit. The product of all input denominators is at most \(2^{B_{\rm in}}\), and \(m\le B_{\rm in}\).

\begin{lemma}[Polynomial numerical bound]\label{lem:bits}
For the constant \(C\) bounding \(T\) by \(C R(n,m)\), define
\begin{equation}\label{eq:binary}
 P_C(B)=2\big(2(B+C(1+2B^2)+1)\big)^9 .
\end{equation}
On a rational instance embedded into the real program, with blank initial memory, every trace entry \(x\) has \(dx=a\) for some integer \(a\) and positive integer \(d\) such that \(|a|,d\le 2^{P_C(B_{\rm in})}\).
\end{lemma}
\begin{proof}
At a proof time \(t\), rank \(i\) uses the envelope
\(s_i(t)=(2(t+1))^{i+1}\).
For each rank keep a common denominator \(d_i\) dividing all higher-rank denominators, with \(1\le d_i\le 2^{s_i(t)}\). A value of rank \(i\) has magnitude at most \(2^{s_i(t)}\) and becomes integral upon multiplication by \(d_i\). These denominators are witnesses. Initially \(t=B_{\rm in}\) and the product of input denominators works at every rank.

The envelope satisfies
\[
 s_j(t)+1\le s_j(t+1),\qquad
 s_j(t)+2s_i(t)\le s_j(t+1)\quad (i<j).
\]
The first inequality covers addition and subtraction at a common rank. The second follows by expanding one factor of \(2(t+2)\) and using \(s_i(t)\le(2(t+1))^j\). In a multiplication at rank \(j\), one argument has a smaller rank \(i\). Multiplying the denominators above \(i\) by \(d_i\) suffices. In division, the divisor has a lower rank \(i\). If nonzero it is \(a_i/d_i\) with \(1\le|a_i|\le 2^{2s_i(t)}\). Its inverse has magnitude at most \(2^{s_i(t)}\), and the higher denominators can be multiplied by \(|a_i|\). Zero is handled by the division test. Earlier represented values remain valid since denominators increase by divisibility. Integer quotient and truncated subtraction also use the bound for a smaller natural number.

For the program itself the certificate assigns ranks at most eight. A product type has separate grades for its two components, and the entries of a list, tree or array have a common grade. At a loop the proof checks preservation of the accumulator and store grades. The metaprogram in \code{BitBound/Certified.lean} takes the actual constant \code{WM.program} as its input and generates applications of the instruction lemmas, including induction for recursive program families. The resulting theorem \code{WM.Bits.program\_grade} is checked by the kernel. Thus the rank condition is proved for this particular code, including both reduction branches.

The auxiliary time advances by at most one per charged operation. Since \(R(n,m)\le1+2m^2\), the final time is at most \(B_{\rm in}+C(1+2B_{\rm in}^2)\). The numerator is bounded by the product of the magnitude and denominator bounds. Twice the rank-eight envelope gives \eqref{eq:binary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose the program of Algorithm~1 with \(J=96\). Each loop is a total bounded iteration. The alternating search invariants justify the feasibility decisions. Lemma~\ref{lem:common} gives the reduction property in the small branch. In the dynamic branch, the size checks and the recursive construction give both query inequalities, and Lemma~\ref{lem:reports} preserves the coefficient bounds. Proposition~\ref{prop:protect} excludes fuel exhaustion without a successful return and proves the reduction property. The second search, parallel-edge replacement and mirror argument therefore give exactly the two required conclusions on original records. Section~\ref{sec:time} bounds the joint evaluation cost. The scratch independence relation in Section~\ref{sec:model} identifies the observable result and time for all starting stores. Uniqueness follows by evaluating at the blank store. The trace estimate and Lemma~\ref{lem:bits} complete the theorem.
\end{proof}

\subsection{What the artifact checks}\label{sec:artifact}

The integrated statement is \code{WM.weighted\_bipartite\_matching\_full} in \code{BitBound/Main.lean}. It quantifies over a program before quantifying over instances. The existential witness is \code{WM.program}. Uniqueness is that of its observed run, even when the optimum is tied. The real instantiation uses Lean's noncomputable real order. The verified object is a program over exact scalar primitives. Its operation count says nothing about the accuracy or running time of a floating-point implementation.

\begin{table}[ht]
\centering\small
\caption{Entry points for checking the argument. Paths beginning with \code{BitBound/} are relative to the project root. The other paths are relative to \code{WeightedMatching/}.}\label{tab:map}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Argument & Files\\
\midrule
Evaluation and observations & \code{Code.lean}, \code{RAM/Code.lean}, \code{Driver/Spec.lean}\\
Feasibility and objective reductions & \code{HK/Theorem.lean}, \code{Mirror/Correct.lean}, \code{Tight/Optimal.lean}\\
Progress and preservation & \code{Scale/Progress.lean}, \code{Scale/Barrier.lean}, \code{Scale/Iteration.lean}\\
Recursive query inequalities & \code{Lift/Matrix.lean}, \code{Lift/Price.lean}, \code{Lift/Cut.lean}\\
Protection and graph routines & \code{Protect/Theorem.lean}, \code{Pricing/Proof.lean}, \code{Ruler/Tree.lean}\\
Reports and the main loop & \code{Root/Pulse.lean}, \code{Batch/Trace.lean}, \code{Engine/Loop.lean}\\
Uniform cost and independence & \code{Fast/Uniform.lean}, \code{Driver/Theorem.lean}, \code{Independence/Driver.lean}\\
Numerical certificate & \code{BitBound/Window.lean}, \code{BitBound/Certified.lean}, \code{BitBound/Main.lean}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Reproduction.}
The companion repository is designated
\url{https://github.com/tomabou/bi_matching_strong}.
The proof uses Lean 4.24.0 and mathlib v4.24.0 with revisions pinned in the Lake manifest. The SHA-256 digest of the file \code{PROOF-SHA256SUMS} for this version is
\begin{center}\footnotesize\ttfamily
ff2b22ac627e0ca2d06fd685860991951f3d695dbf62caa2c4558691113ce6b3
\end{center}
Run \code{bash scripts/cache.sh} and then \code{bash verify.sh} at the project root. The script builds both libraries, prints the statements and their axioms, replays project declarations and runs small examples. The main theorem uses \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The replay rechecks 19,269 declarations in a fresh environment containing the external imports. The main proof reaches 16,029 declarations from 656 modules. Replay uses the same Lean kernel and trusts the imported dependencies. The proof-generating metaprogram is absent from the logical dependency closure of the main theorem.

\paragraph{Tests and their scope.}
For \(4m\le2^{7600}\), \code{Checks.agreement} proves equality of the full and specialized real executions, including the final store and time. The specialization keeps the size calculation and executed tests and omits the unreachable dynamic code. Its rational instantiation was checked on 778 inputs, each with two starting stores. The cases comprise ten individual examples, all 256 assignments of absent, negative, zero or positive status to the four pairs of a \(2\times2\) graph, and all 512 edge supports on \(3\times3\) graphs with prescribed costs. Exhaustive enumeration checks both objectives. For the \(2\times2\) example in the introduction the rational run uses 75,204 charged operations. Enumeration is external to this count. The dynamic branch is covered by the general proof. The separate result \code{Checks.unbounded} constructs arbitrarily large feasible simple inputs passing the size tests.

\section{Discussion}

The potential bounds the number of steps without a minimum gap between costs. Lifting both queries through the same graph and accounting for absolute mass before cancellation bring the reduction below the \(m\sqrt n\) budget. The two unweighted searches still use the full bound.

Two questions remain. Can simpler partition and reporting structures give useful constants at realistic sizes? Can we achieve the same bound using only addition, subtraction and comparison on weights? Our normalized updates use exact quotients.

\paragraph{Disclosure.}
AI tools assisted with the mathematical development, Lean formalization, manuscript preparation and consistency checks. The author is responsible for the manuscript.

\end{document}